\documentclass[11pt]{article}
\usepackage[a4paper,margin=2.5cm]{geometry}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{pgfplots}
\usepgfplotslibrary{groupplots}
\pgfplotsset{compat=1.18}
\usepackage[hidelinks]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}

\newcommand{\E}{\mathbb{E}}
\newcommand{\Pb}{\mathbb{P}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\dd}{\,\mathrm{d}}
\newcommand{\Gb}{\overline{G}}

\title{Competition for light with variable individual growth:\\ finitely many species, arbitrarily similar}
\author{Sebastian Senge\\Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
In a mechanistic model of competition for light, plants trade growth in height against growth of the crown, and with
a strict height hierarchy an unlimited number of species can coexist. We study the same model when the growth of each
plant is multiplied by a random factor, and prove the following.

For growth factors whose logarithm has a suitably integrable analytic density, as for lognormal and gamma factors, and an analytic
trade-off in which the crown vanishes as height increases, every equilibrium has finitely many species in each compact trait range.

For lognormal growth factors and a power-law trade-off, the number of species is bounded by an explicit
constant that depends on the trait range, the amount of variation and the model parameters, but not on the species pool.

In the annual model, for every $n$, some $n$ species on a decreasing trade-off coexist at a stable equilibrium once the variation is small enough.

For lognormal growth factors, each finite set of species has at most one coexistence equilibrium with a closed canopy.

For lognormal growth factors, at every evolutionarily singular point of every such equilibrium, with any number of species and any smooth
trade-off, two types on either side of the singular trait invade each other however similar they are, and they
have a joint equilibrium with the other species in place of the original one. Hence there is no uniform positive limit to similarity.

The first and third statements address conjectures from the literature on the model with variable growth. The last two rest on
counting zeros of exponential sums and of Laplace transforms. All statements except the third also hold for a forest model with
periodic or exponentially distributed disturbance.
\end{abstract}

\section{Introduction}

Trees in a forest compete for light, and a tree that is overtopped loses most of it. A plant that invests in height
stays in the light for longer, and a plant that invests in its crown captures more of the light while it is there. A
mechanistic model of this trade-off was analysed in \cite{detto}. Its canopy follows the perfect plasticity
approximation: at each time the tallest plants fill the canopy, whatever their horizontal position. If all individuals
of a species grow alike, species are ordered in a strict height hierarchy, and the model supports any number of
coexisting species. In the limit of a rich species pool a continuum of species persists.

Individuals of one species do not grow alike. In \cite{detto} each plant therefore receives a random growth factor, with a
parameter $\theta$ such that the variation vanishes as $\theta\to\infty$. Simulations led to two conjectures there: the
infinite diversity of the strict hierarchy is structurally unstable, so that it is lost for every $\theta<\infty$, while small
variation still supports large numbers of species. For two species, invasion plots in \cite{detto} show an
evolutionarily stable strategy when growth varies, and the limit to similarity between a resident and a successful
invader is described as never vanishing. For communities of more than two species, positive limits to similarity are
conjectured.

This paper treats these questions by proof.

\begin{itemize}
\item \emph{Finite diversity} (Theorem~\ref{thm:finite}). If the logarithm of the growth factor has a suitably integrable analytic density,
as for lognormal and gamma factors, and the trade-off is analytic with a crown that vanishes at the tall end, every equilibrium has finitely many species in each compact trait range.
\item \emph{An explicit bound} (Theorem~\ref{thm:count}). For lognormal factors with standard deviation $\sigma$ of the
logarithm, a power-law trade-off and traits in a fixed range, the number of species is at most $C_1/\sigma^2+C_2$ for $\sigma$ in a bounded range, with explicit constants that do not
depend on the pool.
\item \emph{High diversity for small variation} (Theorem~\ref{thm:many}). For every $n$ and every continuous, strictly decreasing trade-off with a trait at the edge of viability, there are $n$ species that coexist
stably once the variation is small enough. This holds for every family of growth laws without atoms that converges to one together with its $\gamma$-th moment, in particular for lognormal and gamma factors.
\item \emph{Uniqueness} (Theorem~\ref{thm:unique}). For lognormal factors a given set of species has at most one
equilibrium with a closed canopy at which all of them are present, and this equilibrium is nondegenerate.
\item \emph{No uniform limit to similarity} (Theorem~\ref{thm:similar}). For lognormal factors, let one species of a
community at an equilibrium with closed canopy sit at an evolutionarily singular trait $x^*$. Then the types $x^*\pm\varepsilon$ invade each other for
every small $\varepsilon>0$, and the community in which they replace the original species has an equilibrium with all species
present. This holds for any number of species, any twice continuously differentiable trade-off and any amount of variation.
\end{itemize}

Finite diversity and arbitrarily similar species are compatible. For a fixed amount of lognormal variation, a power-law trade-off and a fixed trait range the number of species is
bounded, but two of them can be as close as one likes, one on each side of a singular trait. For a resident away from the
singular traits the limit to similarity is positive, in line with the invasion plots of \cite{detto}; it tends to zero as
the resident approaches a singular trait (Figure~\ref{fig}a and Remark~\ref{rem:limit}). For lognormal factors, and read as a bound that is uniform in the resident, the statement
on two species in \cite{detto} hints at a possible gap, and the conjecture for larger communities has the same exception.

\paragraph{Related work.} That analytic fitness functions exclude the coexistence of infinitely many strategies is a
general principle from \cite{gm}. Theorems~\ref{thm:finite} and~\ref{thm:count} apply it to the light competition model and
make it quantitative there. The inequality $s_{xx}+s_{yy}>0$ between second derivatives of the invasion fitness is the classical
criterion for mutual invasibility near a singular strategy \cite{geritz}. The contribution here is that the criterion holds
in this model at every singular point of every community with lognormal growth factors and a closed canopy. Limiting similarity in Lotka--Volterra models is discussed in
\cite{szabo}.

\paragraph{Organization.} Section~\ref{sec:model} derives the growth function. Section~\ref{sec:finite} contains the
results on the number of species, Section~\ref{sec:similar} the results on uniqueness and similarity, and
Section~\ref{sec:single} an explicit formula for one resident. Section~\ref{sec:forest} treats the forest model. The scope of
the numerical checks and of the machine-checked steps is given in Section~\ref{sec:checks}.

\section{Model and growth function}\label{sec:model}

\paragraph{The annual model.} Seeds of all species germinate together at the start of a season of length $T$. A plant of
species $i$ with growth factor $\omega$ has crown area $k_i(\omega t)^\gamma$ and height $r_i(\omega t)^\delta$ at time
$t\in[0,T]$, with $\gamma,\delta>0$. The factors $\omega>0$ are independent and identically distributed over plants, and their law
has no atoms and satisfies $\E[\omega^\gamma]<\infty$. The canopy has unit crown area per unit of ground. At each time the
tallest plants fill it, and a plant that drops out of the canopy at time $t$ sets seeds in proportion to its crown area
at that time, $f k_i(\omega t)^\gamma$, and dies. Plants in the canopy at time $T$ set $f k_i(\omega T)^\gamma$ seeds. A
fraction $g$ of the seeds germinates in the next year, and $F=fg$.

A species is described by its trait $u=\log r$. The trade-off is a positive function $K$ with $k=K(u)$, defined on an open
interval $I$ of traits. A community consists of species with traits $x_1<\dots<x_n$ and densities $N_i>0$, and
$m_i=N_iK(x_i)$ is its crown mass.

\paragraph{Growth.} Write $p$ for the density of $\log\omega$, and
\[
q(z)=\tfrac1\delta\,p(z/\delta)\,e^{\gamma z/\delta},\qquad \Gb(z)=\int_z^\infty q(t)\dd t,\qquad
c=\int_\R q=\E[\omega^\gamma].
\]

\begin{lemma}\label{lem:growth}
In a community with traits $x_i$ and crown masses $m_i$, a plant of trait $u$ that is rare or belongs to the community leaves
on average
\begin{equation}\label{eq:lambda}
\lambda(u)=F\,K(u)\,J(u),\qquad J(u)=\int_\R q(s-u)\,\Phi(B(s))\dd s,\qquad B(s)=\sum_i m_i\,\Gb(s-x_i),
\end{equation}
descendants in the next year, with the light response $\Phi(b)=\min\{1/b,\,T^\gamma\}$.
\end{lemma}

\begin{proof}
The height of a plant is $\rho\,t^\delta$ with $\rho=r\omega^\delta$, so the order of heights does not change during the
season. Put $s=\log\rho=u+\delta\log\omega$. At time $t$ the plants with larger rank have total crown area $t^\gamma B(s)$,
since $\sum_iN_ik_i\E[\omega^\gamma\one\{x_i+\delta\log\omega>s\}]=\sum_im_i\Gb(s-x_i)$. The plant is therefore in the
canopy exactly while $t^\gamma B(s)<1$, and sets $fk\omega^\gamma\min\{1/B(s),T^\gamma\}$ seeds. The average over $\omega$
is \eqref{eq:lambda}.
\end{proof}

The proofs below use only the form \eqref{eq:lambda} and a few properties of $\Phi$, and Section~\ref{sec:forest} shows that a
forest model has the same form. We call $\Phi\colon[0,\infty)\to(0,\infty)$ a \emph{light response} if it is bounded, continuous and
nonincreasing, and there is $b_0\ge0$ such that $\Phi$ is constant on $[0,b_0]$ and twice continuously differentiable with
$\Phi'<0$ on $(b_0,\infty)$, where the derivatives have finite limits at $b_0$. For the annual model $b_0=T^{-\gamma}$. An \emph{equilibrium} is a
community with $\lambda(x_i)=1$ for all $i$. Its canopy is \emph{closed} if $\sum_im_i\,c>b_0$. The function $B$ is strictly
decreasing wherever $q>0$, from $c\sum_im_i$ to $0$, so for $q>0$ on $\R$ a closed canopy means that $\Phi(B(s))$ depends on the community for $s<s^*$, where
$B(s^*)=b_0$ (and $s^*=\infty$ if $b_0=0$).

\section{The number of species}\label{sec:finite}

\begin{theorem}\label{thm:finite}
Suppose that $p$ extends analytically to a strip $|\mathrm{Im}\,z|<a$ such that $\int\sup_{|\eta|\le a'}|p(z+i\eta)|\,e^{\gamma z}\dd z<\infty$
for every $a'<a$, that $K$ is real-analytic on the open interval $I$, and that $K(u)\to0$ at the upper end of $I$. Then in
every equilibrium, stable or not, each compact subset of $I$ contains finitely many species. This includes equilibria with infinitely many
species or a continuum of species.
\end{theorem}

\begin{proof}
The factor $\Phi(B(s))$ in \eqref{eq:lambda} is measurable and bounded, also when the sum in $B$ is replaced by an integral
over a measure on traits. By dominated convergence $J$ extends analytically to $|\mathrm{Im}\,u|<\delta a$, so
$h=FKJ-1$ is real-analytic on $I$. All species of the equilibrium are zeros of $h$. If the zeros had an accumulation point in
$I$, then $h$ would vanish identically. This is impossible, because $FK(u)J(u)\le FK(u)\,\Phi(0)\,c\to0$ at the upper end of $I$.
\end{proof}

The assumption on $p$ holds for lognormal $\omega$, with every $a$, and for gamma distributed $\omega$ of any shape, with
$a=\pi/2$. The assumption on $K$ says that a plant that puts everything into height has no crown.

\begin{theorem}\label{thm:count}
Let $\log\omega\sim N(0,\sigma^2)$ and $K(u)=\kappa e^{-u/\alpha}$ with $\kappa,\alpha>0$, and let $\tau=\delta\sigma$. Let the traits of all species lie in
$[u_{\min},u_{\max}]$. Put $R=u_0-u_{\min}$, where $u_0$ is the smallest number with $u_0\ge u_{\max}$ and
$2F\Phi(0)\,c\,K(u_0)\le1$. Then every equilibrium has at most
\begin{equation}\label{eq:count}
\frac{e^2R^2}{2\tau^2}+\frac{eR}{\alpha}+\log3
\end{equation}
species, stable or not.
\end{theorem}

\begin{proof}
The species are zeros of $g(u)=FJ(u)-1/K(u)$. Here $q$ is $c$ times the density of $N(\mu,\tau^2)$ with
$\mu=\gamma\delta\sigma^2$, so $|q(z-i\eta)|=q(z)e^{\eta^2/(2\tau^2)}$ for real $z,\eta$. Hence $J$ is entire with
$|J(u+i\eta)|\le\Phi(0)\,c\,e^{\eta^2/(2\tau^2)}$, and $g$ is entire. By the choice of $u_0$,
$|g(u_0)|\ge1/K(u_0)-F\Phi(0)c\ge1/(2K(u_0))$. On the circle of radius $eR$ around $u_0$,
\[
\frac{|g(u)|}{|g(u_0)|}\le2K(u_0)\Big(F\Phi(0)\,c\,e^{e^2R^2/(2\tau^2)}+\frac{e^{eR/\alpha}}{K(u_0)}\Big)
\le e^{e^2R^2/(2\tau^2)}+2e^{eR/\alpha}.
\]
All species lie in the disc of radius $R$ around $u_0$. By Jensen's formula each zero in this disc contributes at least
$\log e=1$ to the mean of $\log|g/g(u_0)|$ over the circle, so their number is at most
$\log\big(e^{e^2R^2/(2\tau^2)}+2e^{eR/\alpha}\big)$. For $x,y\ge0$ we have $e^x+2e^y\le3e^{x+y}$, which gives \eqref{eq:count}.
\end{proof}

For $R=0$ all traits coincide and the bound is trivial. The bound grows like $1/\sigma^2$ as the variation vanishes. The next result shows that the number of species does grow without limit.

\begin{theorem}\label{thm:many}
Consider the annual model with growth factors $\omega_\nu$, $\nu=1,2,\dots$, whose laws have no atoms and satisfy $\omega_\nu\to1$ in probability and $\E[\omega_\nu^\gamma]\to1$. Let $n$ species with
traits $x_n<\dots<x_1$ have a positive equilibrium under the strict hierarchy $\omega\equiv1$, with a canopy that the tallest species closes before the end of the season. Then for all
sufficiently large $\nu$ the same species have a locally stable equilibrium with all densities positive. For $K$ continuous and strictly decreasing, such sets of $n$ species exist for every $n$, in every open trait
interval that contains a trait $u^*$ with $FK(u^*)T^\gamma=1$.
\end{theorem}

\begin{proof}
\emph{The strict hierarchy.} In this proof species~1 is the tallest. Let $\omega\equiv1$ and $A_j=\sum_{i\le j}m_i$. Within a species the plants are identical, and as in
\cite{detto} the cohort that is being overtopped leaves the canopy gradually, so the plants of species $j$ see
crown areas uniformly distributed between $A_{j-1}$ and $A_j$. Hence
\[
\lambda_j=\frac F{N_j}\log\frac{A_j}{A_{j-1}}\quad(j\ge2),\qquad \lambda_1=\frac F{N_1}\big(1+\log(m_1T^\gamma)\big),
\]
the second formula for $m_1T^\gamma>1$. Since $\lambda_j$ depends on $N_i$ with $i\le j$ only, the Jacobian matrix of the annual map
$N\mapsto(N_j\lambda_j)_j$ is triangular. At an equilibrium its diagonal entries are
$\frac{z}{(1+z)\log(1+z)}$ with $z=m_j/A_{j-1}>0$ for $j\ge2$, and $\frac1{1+\log y}$ with $y=m_1T^\gamma>1$ for $j=1$. All of
them lie in $(0,1)$, so the equilibrium is hyperbolic and stable.

\emph{Small variation.} It suffices to show that $\lambda_j$ and its derivatives in $N$ converge to their values for $\omega\equiv1$, uniformly
for $N$ in a compact neighbourhood of the equilibrium: a hyperbolic stable fixed point persists under $C^1$-small
perturbations. Let $\omega,\omega'$ be independent with the law of $\omega_\nu$, and $d>0$ the smallest gap between two of
the traits. Since $\omega_\nu\ge0$, the two assumptions on $\omega_\nu$ give $\E|\omega_\nu^\gamma-1|\to0$. For a plant of species $j$ with factor $\omega$ the crown mass above it is
\[
X=\sum_{i}m_i\,\E'\big[\omega'^\gamma\one\{x_i-x_j+\delta\log(\omega'/\omega)>0\}\big].
\]
Replacing $\omega'^\gamma$ by $1$ changes each summand by at most $m_i\,\E|\omega'^\gamma-1|\to0$. For $i\ne j$ the indicator then differs from its value for $\omega\equiv1$ only if
$\delta|\log(\omega'/\omega)|\ge d$, which has probability tending to $0$. So these terms converge in $L^1$ to $m_i$ for $i<j$ and to $0$ for $i>j$. For $i=j$ the remaining
term is $m_j\Pb'(\omega'>\omega)=m_j(1-U)$, where $U$, the distribution function of $\omega$ taken at $\omega$, is uniform on $[0,1]$ because the law has no atoms. Hence
$X-(A_{j-1}+m_j(1-U))\to0$ in $L^1$, uniformly for $N$ in compact sets, and the same holds for the derivatives of $X$ in $N$, since $X$ is linear in $N$. The function $\Phi$ is bounded and Lipschitz, and
$\Phi'$ is bounded and continuous except at $T^{-\gamma}$. The probability that $A_{j-1}+m_j(1-U)$ lies within $\eta$ of $T^{-\gamma}$ is at most $2\eta/m_j$. The value $X=T^{-\gamma}$ itself has probability zero, since
$m_j\,\E'[\omega'^\gamma\one\{\omega'>\omega\}]$ decreases strictly across every set of values $\omega$ of positive probability and the other summands do not increase, so $\lambda_j$ is continuously differentiable for each $\nu$. With
$\E|\omega_\nu^\gamma-1|\to0$ this gives the uniform convergence of $\lambda_j=FK(x_j)\E[\omega^\gamma\Phi(X)]$ and of its first derivatives, and the limits are the formulas above and their derivatives.

\emph{Existence.} Let $FK(u^*)T^\gamma=1$, and let $\eta>0$. For $x_1<u^*$ close to $u^*$, $y_0=FK(x_1)T^\gamma$ is slightly larger than $1$. The equation
$\lambda_1=1$ reads $Y/(1+\log Y)=y_0$ with $Y=m_1T^\gamma$. Its left side increases on $[1,\infty)$ from the value $1$, so there is exactly one
solution $Y>1$, and $Y\to1$ as $y_0\to1$. Given $m_1,\dots,m_{j-1}$, choose $x_j$ with $FK(x_j)=(1+\eta)A_{j-1}$. The equation $\lambda_j=1$
reads $z/\log(1+z)=1+\eta$ with $z=m_j/A_{j-1}$, and has exactly one solution $z>0$, which tends to $0$ as $\eta\to0$. Hence all
$A_j$ with $j\le n$ are as close to $T^{-\gamma}$ as we like when $y_0-1$ and $\eta$ are small, and by continuity of $K$ the traits $x_j$ exist and lie
in the given interval. They decrease in $j$: for $j\ge3$ since $A_{j-1}>A_{j-2}$, and for $j=2$ since
$FK(x_2)>m_1=y_0(1+\log Y)T^{-\gamma}>FK(x_1)$.
\end{proof}

\section{Uniqueness and similar species}\label{sec:similar}

From here on $\log\omega\sim N(0,\sigma^2)$ with $\sigma>0$, and $\tau=\delta\sigma$, $\mu=\gamma\delta\sigma^2$. Then $q$ is $c$ times the
density of $N(\mu,\tau^2)$, and for each $x$
\begin{equation}\label{eq:expo}
q(s-x)=\frac{c}{\sqrt{2\pi}\,\tau}\,e^{-(s-\mu)^2/(2\tau^2)}\,e^{-x^2/(2\tau^2)}\,e^{x(s-\mu)/\tau^2}.
\end{equation}
So a combination of functions $q(\cdot-x_i)$ is a positive function times a sum of exponentials in $s$, and $\int q(s-y)w(s)\dd s$ is a positive
function of $y$ times a Laplace transform of $w(s)e^{-(s-\mu)^2/(2\tau^2)}$. The proofs count zeros of both. A function $w$ on $\R$ \emph{has at most $m$ sign
changes} if there are no $s_0<\dots<s_{m+1}$ with $w(s_i)w(s_{i+1})<0$ for all $i\le m$. The sign changes of a finite sequence are counted after deleting zeros.

\begin{lemma}\label{lem:zeros}
\begin{enumerate}
\item[(a)] Let $\ell_1<\dots<\ell_N$ and let $a_1,\dots,a_N$ be real, not all zero. The number of real zeros of $\sum_ia_ie^{\ell_is}$, counted with
multiplicity, is at most the number of sign changes of $a_1,\dots,a_N$.
\item[(b)] Let $w$ be piecewise continuous with finitely many pieces, not zero almost everywhere, with $m$ sign changes and $\int|w(s)|(1+|s|)^m e^{ys}\dd s<\infty$ for all real $y$.
Then $W(y)=\int w(s)e^{ys}\dd s$ has at most $m$ real zeros, counted with multiplicity.
\item[(c)] Let $v$ be continuous and integrable. The function $s\mapsto\int_s^\infty v$ has at most as many sign changes as $v$.
\end{enumerate}
\end{lemma}

\begin{proof}
Part (a) is Descartes' rule of signs for exponential sums, see \cite[Part V]{ps}; it follows like (b).
For (b) use induction on $m$. If $m=0$, then $W$ has no zero. If $m\ge1$, let $s_1$ be the boundary between the first two sign blocks of $w$. The function
$e^{-s_1y}W(y)=\int w(s)e^{(s-s_1)y}\dd s$ has the zeros of $W$, and its derivative is $e^{-s_1y}$ times the transform of $(s-s_1)w(s)$, which has $m-1$
sign changes. By Rolle's theorem the number of zeros drops by at most one when passing to the derivative.
For (c) let $V(s)=\int_s^\infty v$ have alternating signs at $s_0<\dots<s_m$. Then
$\int_{s_{i}}^{s_{i+1}}v=V(s_i)-V(s_{i+1})$ has the sign of $V(s_i)$ for $i<m$, and $\int_{s_m}^\infty v=V(s_m)$. So $v$ takes values with these $m+1$ alternating signs
on consecutive intervals.
\end{proof}

\begin{theorem}\label{thm:unique}
Let $\log\omega\sim N(0,\sigma^2)$, let $\Phi$ be a light response, and let $x_1<\dots<x_n$ be traits. There is at most one vector $m\in(0,\infty)^n$ of crown
masses for which the community is an equilibrium with closed canopy. At this equilibrium the matrix
\[
A_{ij}=-\int q(s-x_i)\,\Phi'(B(s))\,\Gb(s-x_j)\dd s,\qquad 1\le i,j\le n,
\]
of the linearized equilibrium conditions is invertible.
\end{theorem}

\begin{proof}
Let $m\neq\tilde m$ be two such vectors, with profiles $B$ and $\tilde B$, and put $d=m-\tilde m$, $D=B-\tilde B=\sum_id_i\Gb(\cdot-x_i)$ and
$w=\Phi(B)-\Phi(\tilde B)$. At both equilibria $J(x_i)=1/(FK(x_i))$, so
\begin{equation}\label{eq:nzeros}
\int q(s-x_i)\,w(s)\dd s=0,\qquad i=1,\dots,n.
\end{equation}
Since $\Phi$ is nonincreasing, $w$ is never of the same strict sign as $D$. So $w$ has at most as many sign changes as $D$, and by
Lemma~\ref{lem:zeros}(c) at most as many as $\sum_id_iq(\cdot-x_i)$. By \eqref{eq:expo} and Lemma~\ref{lem:zeros}(a) that is at most $n-1$. If $w$
were not zero almost everywhere, then by \eqref{eq:expo} and Lemma~\ref{lem:zeros}(b) the left side of \eqref{eq:nzeros}, as a function of $x_i$, would have at most $n-1$ zeros,
which contradicts \eqref{eq:nzeros}. So $\Phi(B)=\Phi(\tilde B)$ everywhere. For $s$ near $-\infty$ we have $B(s),\tilde B(s)>b_0$, where $\Phi$ is strictly decreasing, so
$D=0$ there. Then $\sum_id_iq(\cdot-x_i)=-D'$ vanishes on a half-line, and $d=0$ by the linear independence of the exponentials in
\eqref{eq:expo}, a contradiction.

The second statement has the same proof. If $Ad=0$, then $w=\Phi'(B)\sum_id_i\Gb(\cdot-x_i)$ satisfies \eqref{eq:nzeros}. Hence $w=0$ almost everywhere,
and since $\Phi'(B)<0$ near $-\infty$, again $d=0$.
\end{proof}

\paragraph{Invasion fitness.} Let $K$ be twice continuously differentiable, and consider an equilibrium with closed canopy, traits $x_1<\dots<x_n$ and
crown masses $m_i>0$. Fix a species $k$. The function $(y,x,m)\mapsto\int q(s-y)\Phi(B(s))\dd s$, where $B$ belongs to the community with $x$ in place of
$x_k$ and crown masses $m$, is twice continuously differentiable. Indeed, one can differentiate under the integral on both sides of the point
$s^*$ with $B(s^*)=b_0$, and $s^*$ depends smoothly on the parameters since $B'<0$. By Theorem~\ref{thm:unique} and the implicit function theorem there is, for $x$ near
$x_k$, an equilibrium of the community with $x$ in place of $x_k$, with crown masses that are twice continuously differentiable in $x$. Let $E(x)=\Phi(B)$ be its light profile, and let
\[
s(y,x)=\log\lambda(y)=\log F+\log K(y)+\log\int q(s-y)\,E(x)(s)\dd s
\]
be the growth rate of a rare type $y$ in it. By construction $s(x,x)=0$. The trait $x_k$ is \emph{singular} if $\partial_ys(y,x_k)=0$ at
$y=x_k$. We write $s_{yy}$ and $s_{xx}$ for the second derivatives at $(x_k,x_k)$.

\begin{theorem}\label{thm:similar}
Let $\log\omega\sim N(0,\sigma^2)$, let $\Phi$ be a light response, let $K$ be twice continuously differentiable, and consider an equilibrium of $n\ge1$ species with closed canopy.
\begin{enumerate}
\item[(a)] If $x_k$ is singular, then $s_{xx}+s_{yy}>0$.
\item[(b)] If $x_k$ is singular, then for every small $\varepsilon>0$ the types $x_k-\varepsilon$ and $x_k+\varepsilon$ invade each other:
$s(x_k-\varepsilon,x_k+\varepsilon)>0$ and $s(x_k+\varepsilon,x_k-\varepsilon)>0$.
\item[(c)] If $x_k$ is singular, then for every small $\varepsilon>0$ there is exactly one equilibrium with closed canopy that consists of the $n+1$ species with traits
$x_k-\varepsilon$, $x_k+\varepsilon$ and $x_i$, $i\ne k$, all with positive densities.
\end{enumerate}
\end{theorem}

\begin{proof}
\emph{(a) Reduction to a slope.} Write $s(y,x)=\rho(y,E(x))$. Differentiating $\rho(x,E(x))=0$ twice at $x=x_k$ gives, with $E'$ and $E''$ the derivatives of
$x\mapsto E(x)$,
\[
\rho_{yy}+2\,\partial_y\rho_E(y)[E']+\rho_{EE}[E',E']+\rho_E[E'']=0 .
\]
Here $\rho_E[E'']$ stands for $J(y)^{-1}\,\partial_x^2\int q(s-y)E(x)(s)\dd s$, since $E'$ may jump at $s^*$. The last two terms are $s_{xx}$, and $\rho_{yy}=s_{yy}$. Therefore
\begin{equation}\label{eq:slope}
s_{xx}+s_{yy}=-2f'(x_k),\qquad f(y)=\rho_E(y)[E']=\frac{\int q(s-y)\,w(s)\dd s}{J(y)},\qquad w=\Phi'(B)\,B_x,
\end{equation}
where $B_x$ is the derivative of the crown profile with respect to $x$. Since $\partial_x\Gb(s-x)=q(s-x)$,
\[
B_x=m_k\,q(\cdot-x_k)+\sum_ic_i\,\Gb(\cdot-x_i)
\]
with the derivatives $c_i$ of the crown masses. The function $f$ vanishes at all $x_i$ with $i\ne k$, because species $i$ keeps growth one. It also vanishes at $x_k$, since
differentiating $\rho(x,E(x))=0$ once gives $f(x_k)=-\rho_y(x_k,E(x_k))$, which is zero for singular $x_k$.

\emph{Counting.} So $f$ has the $n$ zeros $x_1,\dots,x_n$. We have
\begin{equation}\label{eq:Pdef}
v:=-\partial_sB_x=\sum_ic_i\,q(\cdot-x_i)-m_k\,q'(\cdot-x_k),
\end{equation}
and $-q'(\cdot-x_k)$ is the limit of $h^{-1}\big(q(\cdot-x_k-h)-q(\cdot-x_k)\big)$ as $h\to0^+$, locally uniformly. So $v$ is the locally uniform limit of
\[
v_h=\sum_{i\neq k}c_i\,q(\cdot-x_i)+\Big(c_k-\frac{m_k}h\Big)q(\cdot-x_k)+\frac{m_k}h\,q(\cdot-x_k-h).
\]
For small $h$ the coefficients of $v_h$, ordered by trait, are
\begin{equation}\label{eq:seq}
c_1,\dots,c_{k-1},\,-,\,+,\,c_{k+1},\dots,c_n ,
\end{equation}
where $\mp$ stand for a negative and a positive number, because $m_k>0$. This sequence has $n+1$ terms, so it has $S\le n$ sign changes. By \eqref{eq:expo} and
Lemma~\ref{lem:zeros}(a), $v_h$ has at most $S$ sign changes. Sign changes cannot be gained in a limit, so $v$ has at most $S$, and $B_x$ has at most $S$ by
Lemma~\ref{lem:zeros}(c). Since $\Phi'\le0$, $w$ also has at most $S$.

The function $w$ is not zero almost everywhere. Otherwise $B_x$ would vanish near $-\infty$, where $\Phi'(B)<0$, and so would $v$. But $v$ is a positive function times
$\sum_ia_ie^{x_is/\tau^2}+a\,s\,e^{x_ks/\tau^2}$ with $a\ne0$, which does not vanish on an interval. By Lemma~\ref{lem:zeros}(b) and \eqref{eq:slope}, $f$ has at most $S$
zeros with multiplicity. It has $n$, so $S=n$, and three things follow. The zeros of $f$ are exactly $x_1,\dots,x_n$, and they are simple. The function $B_x$ has exactly $n$ sign changes. The sequence
\eqref{eq:seq} alternates.

\emph{Signs.} In an alternating sequence with a negative $k$-th term the first term has the sign $(-1)^k$. The functions
$v$ and $B_x$ have $n$ sign changes each, the maximal number, and the sign of $v$ near $-\infty$ is that of the first term of \eqref{eq:seq}: the term with the smallest exponent
dominates, and for $k=1$ this is the term $a\,s\,e^{x_1s/\tau^2}$, which is negative near $-\infty$ since $-q'(s-x_1)$ is. If $B_x$ has signs
$\epsilon,-\epsilon,\dots$ on its $n+1$ intervals, the proof of Lemma~\ref{lem:zeros}(c) shows that $v$ takes the signs $\epsilon,-\epsilon,\dots$ in this order. As $v$ has only $n$ sign
changes, $\epsilon$ is the sign of $v$ near $-\infty$. So $B_x$ has the sign $(-1)^k$ near $-\infty$, and $w$ has the sign $(-1)^{k+1}$ there.
As $y\to-\infty$, the integral $\int q(s-y)w(s)\dd s$ takes the sign of $w$ near $-\infty$: by \eqref{eq:expo} it is a positive function of $y$ times
$\int\tilde w(s)e^{ys/\tau^2}\dd s$ with $\tilde w=we^{-(s-\mu)^2/(2\tau^2)}$. If $w$ has one strict sign on $(-\infty,a)$ and $a'<a$, then for $y<0$ the part over $(-\infty,a')$ is at
least a positive constant times $e^{ya'/\tau^2}$ in absolute value, and the part over $(a,\infty)$ is at most a constant times $e^{ya/\tau^2}$, which is of smaller order. So $f$ has the sign $(-1)^{k+1}$ on
$(-\infty,x_1)$. After the $k$ simple zeros $x_1,\dots,x_k$ it is negative just above $x_k$. Hence $f'(x_k)<0$, and $s_{xx}+s_{yy}>0$.

\emph{(b)} Since $s(x,x)=0$ near $x_k$ and $s_y=0$ at $(x_k,x_k)$, also $s_x=0$ and $s_{xx}+2s_{xy}+s_{yy}=0$ there. Taylor's formula gives
\[
s(x_k\mp\varepsilon,x_k\pm\varepsilon)=\tfrac{\varepsilon^2}2\,(s_{yy}-2s_{xy}+s_{xx})+o(\varepsilon^2)=\varepsilon^2(s_{xx}+s_{yy})+o(\varepsilon^2)>0 .
\]

\emph{(c)} For $p\in[0,1]$ let the types $x_k-\varepsilon$ and $x_k+\varepsilon$ have crown masses $pM$ and $(1-p)M$. Consider the $n$ equations
\[
\log\lambda(x_i)=0\ \ (i\ne k),\qquad p\log\lambda(x_k-\varepsilon)+(1-p)\log\lambda(x_k+\varepsilon)=0
\]
for the unknowns $M$ and $m_i$, $i\neq k$. At $\varepsilon=0$ they do not depend on $p$. They are the equilibrium conditions of the original community, and their linearization is
invertible by Theorem~\ref{thm:unique}. By the implicit function theorem and compactness of $[0,1]$ there is, for all small $\varepsilon>0$, a solution near the original crown
masses that is continuous in $p$. Along it let $\Delta(p)=\log\lambda(x_k-\varepsilon)-\log\lambda(x_k+\varepsilon)$. At $p=0$ the solution is the equilibrium
with $x_k+\varepsilon$ in place of $x_k$, so $\Delta(0)=s(x_k-\varepsilon,x_k+\varepsilon)>0$ by (b). In the same way
$\Delta(1)=-s(x_k+\varepsilon,x_k-\varepsilon)<0$. So $\Delta(p)=0$ for some $p\in(0,1)$. There both types have growth one and all $n+1$ crown masses are positive. The canopy is closed for small $\varepsilon$, and
uniqueness is Theorem~\ref{thm:unique}.
\end{proof}

\begin{remark}\label{rem:limit}
If $x_k$ is not singular, then $s_x=-s_y\ne0$ at $(x_k,x_k)$, so $s(y,x)$ and $s(x,y)$ have opposite signs for $x\neq y$ close enough to $x_k$. Two types near $x_k$ then do not invade each
other, and the limit to similarity is positive there. It tends to zero at a singular trait: by (b) the resident $x_k+\varepsilon$ and the type $x_k-\varepsilon$, at distance $2\varepsilon$, invade each other.
\end{remark}

\begin{remark}
Part (c) says nothing about the stability of the new equilibrium. In the example of Figure~\ref{fig}b it is stable for the annual map.
\end{remark}

\begin{figure}[t]
\centering
\begin{tikzpicture}
\begin{groupplot}[group style={group size=2 by 1, horizontal sep=1.9cm}, width=0.46\linewidth, height=0.40\linewidth,
  tick label style={font=\footnotesize}, label style={font=\footnotesize}, title style={font=\footnotesize, at={(0,1.02)}, anchor=south west}]
\nextgroupplot[title={\textbf{a}}, xlabel={trait of type 1, $(y-x^*)/\tau$}, ylabel={trait of type 2, $(x-x^*)/\tau$}, ylabel style={yshift=-3pt},
  xmin=-1, xmax=1, ymin=-1, ymax=1, axis equal image=false]
\addplot[only marks, mark=square*, mark size=1.1pt, blue!35, mark options={draw=blue!35, fill=blue!35}] table[x=a,y=b]{data/mutual_csv.tex};
\addplot[black, dashed, domain=-1:1, samples=2]{x};
\addplot[only marks, mark=*, mark size=1.6pt, black] coordinates {(0,0)};
\nextgroupplot[title={\textbf{b}}, xlabel={trait $y$}, ylabel={$\log\lambda(y)$}, xmin=-1.35, xmax=1.75, ymin=-0.055, ymax=0.045,
  scaled y ticks=false, yticklabel style={/pgf/number format/fixed, /pgf/number format/precision=2},
  legend style={font=\scriptsize, draw=none, fill=none, at={(0.5,1.02)}, anchor=south, legend columns=2}]
\addplot[black!45, thin, forget plot, domain=-1.35:1.75, samples=2]{0};
\addplot[blue!70!black, thick] table[x=y,y=three]{data/landscape_csv.tex};
\addplot[orange!85!black, thick, dashed] table[x=y,y=four]{data/landscape_csv.tex};
\legend{three species, four species}
\end{groupplot}
\end{tikzpicture}
\caption{Lognormal growth factors with $\sigma=0.4$, trade-off $K(u)=e^{-u}$, $\gamma=2$, $\delta=T=1$, $F=4$. \textbf{a}~Pairs of types that
invade each other (shaded), near the singular trait $x^*=1.2516$ of a single resident. The region touches the diagonal (dashed) only at the singular trait (dot).
\textbf{b}~Growth rate of a rare type in the community with traits $-1$, $0.2$ and $1.2708$, whose tallest species is singular, and in the community in which that
species is replaced by the pair $1.2708\pm0.12$. Residents have growth rate zero.}
\label{fig}
\end{figure}

\section{One resident: an explicit formula}\label{sec:single}

For the annual model with a single resident the sum of second derivatives depends on one number, the canopy load $M=m\,c\,T^\gamma$. The canopy is closed if and only
if $M>1$. Let $\varphi$ and $N$ be the density and the distribution function of the standard normal law, $L=-\log(1-N)$, and $L'=\varphi/(1-N)$ its hazard rate.

\begin{proposition}\label{prop:single}
In the annual model with $\log\omega\sim N(0,\sigma^2)$ and $K$ twice continuously differentiable, let $x^*$ be a singular trait of a single resident with $M>1$. With $v_0=L^{-1}(\log M)$,
$A=\int_{-\infty}^{v_0}L$, $H=\int_{-\infty}^{v_0}(v_0-v)L(v)\dd v$, and $L$, $L'$ taken at $v_0$,
\[
s_{xx}+s_{yy}=\frac2{\tau^2}\cdot\frac{2LH-A^2+L'A-L^2}{L\,(1+L)} .
\]
\end{proposition}

\begin{proof}
With $v=(s-x-\mu)/\tau$ and $\zeta=(y-x)/\tau$ the growth rate is
$s(y,x)=\log(FcT^\gamma)+\log K(y)+\log P(\zeta,M(x))$, where
$P(\zeta,M)=\int\varphi(v-\zeta)\min\{1/(M(1-N(v))),1\}\dd v$. Put $\kappa=\log K$ and $\psi=\log P$. Differentiating
$\log(FcT^\gamma)+\kappa(x)+\psi(0,M(x))=0$ twice and inserting $\kappa'=-\psi_\zeta/\tau$ at the singular point gives
$s_{xx}+s_{yy}=\frac2{\tau^2}\big(\psi_{\zeta\zeta}-\psi_{\zeta M}\psi_\zeta/\psi_M\big)=\frac{2}{\tau^2P}\big(P_{\zeta\zeta}-P_{\zeta M}P_\zeta/P_M\big)$. Let
$\mu_j=\int_{-\infty}^{v_0}v^jL'(v)\dd v$, so $\mu_0=L(v_0)=\log M$, and note that $M(1-N(v_0))=1$ and $M\varphi(v_0)=L'(v_0)$. At $\zeta=0$ this gives
\begin{gather*}
MP=\mu_0+1,\qquad M^2P_M=-\mu_0,\qquad M^2P_{\zeta M}=-\mu_1,\\
MP_\zeta=\mu_1+L',\qquad MP_{\zeta\zeta}=\mu_2-\mu_0+v_0L' .
\end{gather*}
Hence $s_{xx}+s_{yy}=\frac2{\tau^2}\,\frac{\mu_0\mu_2-\mu_1^2-\mu_0^2+L'(v_0\mu_0-\mu_1)}{\mu_0(1+\mu_0)}$. Integration by parts gives $v_0\mu_0-\mu_1=A$ and
$\mu_0\mu_2-\mu_1^2=2LH-A^2$.
\end{proof}

By Theorem~\ref{thm:similar} the numerator is positive for every $M>1$ that occurs at a singular trait. Every $M>1$ does occur, so it is positive for all $v_0$: we have
$MP_\zeta=\mu_1+L'=\int_{-\infty}^{v_0}L'^2>0$, because $L''=L'(L'-v)$, and the power law $K(u)=\kappa e^{-u/\alpha}$ with $1/\alpha=P_\zeta/(\tau P)$ and suitable $\kappa$ has a singular trait with this $M$.

\begin{proposition}\label{prop:exists}
In the annual model with $\log\omega\sim N(0,\sigma^2)$ and $K(u)=\kappa e^{-u/\alpha}$ on $\R$, a singular trait of a single resident with closed canopy exists for all $\sigma,\kappa,\alpha,F>0$.
\end{proposition}

\begin{proof}
An equilibrium with closed canopy at trait $x$ requires $FcT^\gamma K(x)P(0,M)=1$ with $M>1$. The function $P(0,\cdot)$ decreases strictly and continuously from $1$ at $M=1$ to $0$ as
$M\to\infty$, so there is exactly one such $M(x)$ whenever $FcT^\gamma K(x)>1$. It is continuous in $x$, tends to $1$ at the upper end of this range of traits, and
tends to $\infty$ as $x\to-\infty$. The selection gradient is $\partial_ys=-\frac1\alpha+\frac1\tau\,\frac{P_\zeta}{P}=-\frac1\alpha+\frac1\tau\,\frac{\mu_1+L'}{\mu_0+1}$. As $M\to1$ we have
$P_\zeta\to\int v\varphi(v)\dd v=0$ and $P\to1$, so the gradient tends to $-1/\alpha<0$. As $M\to\infty$ also $v_0\to\infty$. For every constant $C>0$,
$\mu_1\ge C\big(L(v_0)-L(C)\big)+\int_{-\infty}^{C}vL'(v)\dd v$ when $v_0\ge C$, so $\mu_1/(\mu_0+1)\to\infty$, and the gradient tends to $\infty$. It vanishes in between.
\end{proof}

\begin{corollary}
In the annual model with lognormal growth factors and a power-law trade-off, there are for every $\sigma>0$ pairs of species with traits as similar as one likes that have a common equilibrium
with positive densities.
\end{corollary}

\section{The forest model}\label{sec:forest}

In the forest model of \cite{detto} a disturbance kills all trees of a patch, and surviving seeds and juveniles start again together. As there, only the plants present at the disturbance establish, and seeds that arrive later in the life of the patch do not, so each patch holds one cohort. We add the growth factor $\omega$, and assume that a tree in the canopy
sets seed at a rate proportional to its crown area, that no tree dies between disturbances except by dropping out of the canopy, and that the survival of seeds and juveniles is the same for all species. Let $D$ be the age at which a patch is disturbed, with
$\E[D^{\gamma+1}]<\infty$.

A tree of rank $s$ is in the canopy until $t^\gamma B(s)$ reaches one, as in Lemma~\ref{lem:growth}. Up to the disturbance it sets a number of seeds proportional to
$k\omega^\gamma\int_0^{\min\{D,B(s)^{-1/\gamma}\}}t^\gamma\dd t$. Under periodic disturbance, and under random disturbance with the seed pool at its mean as in \cite{detto},
the growth function therefore has the form \eqref{eq:lambda} with
\begin{equation}\label{eq:forest}
\Phi(b)=\int_0^{b^{-1/\gamma}}t^\gamma\,\Pb(D>t)\dd t,\qquad \Phi(0)=\frac{\E[D^{\gamma+1}]}{\gamma+1},\qquad
\Phi'(b)=-\frac1\gamma\,b^{-2-1/\gamma}\,\Pb\big(D>b^{-1/\gamma}\big),
\end{equation}
and with a constant $F$ that contains the common factors.

\begin{proposition}
For periodic disturbance, $D=t_0$, and for exponentially distributed $D$, the function \eqref{eq:forest} is a light response, with $b_0=t_0^{-\gamma}$ and $b_0=0$. So
Theorems~\ref{thm:finite}, \ref{thm:count}, \ref{thm:unique} and~\ref{thm:similar} hold for the forest model with these disturbances.
\end{proposition}

\begin{proof}
For $D=t_0$ the probability in \eqref{eq:forest} is $1$ for $b>t_0^{-\gamma}$ and $0$ for $b\le t_0^{-\gamma}$. For exponential $D$ it is $e^{-\beta b^{-1/\gamma}}$ with a rate $\beta>0$, which is positive and smooth for $b>0$, and
which makes $\Phi'$ and $\Phi''$ tend to $0$ as $b\to0$. Both functions are bounded by $\Phi(0)$.
\end{proof}

For exponential disturbance every canopy is closed in the sense used here. For periodic disturbance a closed canopy is one that closes before the disturbance.

\section{Scope and checks}\label{sec:checks}

\paragraph{Scope.} Theorems~\ref{thm:finite} and~\ref{thm:count} are upper bounds, and \eqref{eq:count} is not claimed to be sharp. Theorems~\ref{thm:unique} and~\ref{thm:similar} use the Gaussian form
\eqref{eq:expo} and are stated for lognormal growth factors. They concern equilibria and invasion by rare types. Stability of the equilibria is proved only in Theorem~\ref{thm:many}. Species may differ in their
crown and height coefficients, but not in $\gamma$, $\delta$, the law of $\omega$, seed production per crown area or survival.

\paragraph{Numerical checks.} The scripts in \cite{repo} compare \eqref{eq:lambda} with an individual-based simulation of the annual model. For the setting of Figure~\ref{fig}a, with
$M=3.590$, Proposition~\ref{prop:single} gives $s_{xx}+s_{yy}=1.479$, in agreement with finite differences. For random communities of up to five species the scripts confirm that $\det A>0$ and that
$f'(x_k)<0$. For the community of Figure~\ref{fig}b they confirm the equilibrium of four species and its stability under the annual map.

\paragraph{Machine-checked steps.} The following steps are proved in Lean~4 with Mathlib, with the standard axioms only: a real-analytic growth function that tends to zero relative to $1/F$ at the tall end has finitely many
unit values in compact trait ranges (the last step of Theorem~\ref{thm:finite}); the inequality $\log(e^x+2e^y)\le x+y+\log3$; the bound $0<z/((1+z)\log(1+z))<1$; the positivity of the numerator in Proposition~\ref{prop:single}, given
that the normal hazard rate is increasing and convex and given its limits at $-\infty$; and, given an expansion of $s$ to second order with a cubic remainder bound (which holds for three times continuously differentiable $K$), the mutual invasion in Theorem~\ref{thm:similar}(b) and the intermediate value step in (c). The other steps are proved in this paper only.
The files are in the directory \texttt{laif/light-competition} of \cite{repo}.

\section*{Use of AI}

The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The
author chose the problems and the checking rules, reviewed the claims, and is responsible for the content. The Lean files in the repository machine-check the steps listed in Section~\ref{sec:checks}.

\end{document}